\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{mathrsfs,amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{enumitem,aliascnt,needspace}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[
  backend=biber,
  style=alphabetic,
  sorting=nyt,
  maxnames=99,
  giveninits=true,
  doi=true,
  url=false,
  isbn=false,
  eprint=true
]{biblatex}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}
\hypersetup{
  pdftitle={Finite model spaces and coherent sheaf models},
  pdfauthor={Zhenyu Sun},
  pdfkeywords={coherent theory, finite model, Stone space, pretopos, condensed category, Yoneda extension}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\crefname{remark}{Remark}{Remarks}
\newcommand{\Set}{\mathbf{Set}}
\newcommand{\Fin}{\mathbf{Fin}}
\newcommand{\Sh}{\mathbf{Sh}}
\newcommand{\Ab}{\mathbf{Ab}}
\newcommand{\FinAb}{\mathbf{FinAb}}
\newcommand{\Pt}{\mathbf{Pt}}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\CMod}{\operatorname{CMod}}
\newcommand{\CAb}{\operatorname{CAb}}
\newcommand{\FinMod}{\operatorname{FinMod}}
\newcommand{\FinBund}{\operatorname{FinBund}}
\newcommand{\Cons}{\operatorname{Cons}}
\newcommand{\Partcl}{\operatorname{Part}_{\mathrm{cl}}}
\newcommand{\LC}{\operatorname{LC}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\sem}[1]{\lVert#1\rVert}

\title{Finite model spaces and coherent sheaf models}
\author{Zhenyu Sun}
\date{November 19, 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $T$ be a finitary coherent theory with finitely many sorts. We describe
coherent sheaf-valued models over a Stone space as continuous families in
a topological category of finite $T$-models and all their homomorphisms.
We prove that every such family over every Stone base is constant up to
isomorphism on a finite clopen partition if and only if each fixed finite carrier admits only
finitely many $T$-structures. It suffices to test the partition property
over $\beta\mathbb N$. Equivalently, at each bound on the sort
cardinalities, a finite subsignature detects all homomorphisms between
the bounded models. This condition holds for finite signatures and is
invariant under coherent Morita equivalence. It characterizes when the
canonical functor from the discrete condensed category of finite models
to the coherent condensed category of points is an equivalence.
For finite locally constant abelian-group sheaves, we compute first
Yoneda extensions as sections of a finite locally constant sheaf and
prove that all higher Yoneda extensions in their category vanish.

\smallskip
\noindent\textit{Keywords.} coherent theory, finite model, Stone space, pretopos, condensed category, Yoneda extension.
\end{abstract}

\tableofcontents

\section{Introduction}

Let $T$ be a coherent first-order theory and let $K$ be a Stone space.
A $\Sh(K)$-valued model is coherent if the inverse-image functor of
its classifying geometric morphism preserves coherent objects. Every
coherent formula then defines a finite locally constant sheaf. We ask
when a single finite clopen partition of $K$ makes the entire model
constant on each part.

The distinction already appears with one finite underlying sort. On
$\beta\mathbb N$, take the constant set $\{0,1\}$, name its two
elements, and interpret additional constants $c_n$ by the characteristic
functions of the clopen singletons $\{n\}$. Each formula involves only
finitely many named elements and has a finite clopen description. The
stalks at distinct natural numbers disagree on a named element, and
an isomorphism must fix both $0$ and $1$. These stalks are pairwise
nonisomorphic, so no finite partition trivializes the model.

Suppose now that $T$ has finitely many sorts,
while its sets of symbols and axioms may be arbitrary. For a finite
carrier $A=(A_s)_s$, give the set $\operatorname{Str}_T(A)$ of labelled
$T$-structures the topology induced by the product of all finite
operation and relation tables. Each coherent axiom defines a clopen
condition, so $\operatorname{Str}_T(A)$ is a Stone space. If the sort
sheaves are fixed as the constant sheaves with fibres $A_s$, their
coherent $T$-structures correspond to continuous maps
$K\to\operatorname{Str}_T(A)$.

Assembling the structure spaces and the spaces of homomorphisms produces
a topological category $\mathfrak M_T$. Its continuous families over $K$
form a category $\operatorname{Fam}_T(K)$. The first main result is the
natural equivalence
\begin{equation}
\label{eq:intro-continuous}
\operatorname{Fam}_T(K)\simeq\CMod_T(\Sh(K))
\end{equation}
of \cref{str:all-families}. For each fixed carrier,
permutations of the labels act on the structures and account for all
isomorphisms between structures on that carrier.
Each coherent formula defines a clopen family of
solutions whose pullback gives the formula's interpretation.

The classification of finite clopen model bundles depends on the condition
\begin{equation*}
\tag{F}\label{eq:condition-F}
\operatorname{Str}_T(A)\text{ is finite for every finite carrier }A.
\end{equation*}
By \cref{str:finite-bundle-criterion}, condition \eqref{eq:condition-F}
is equivalent to each of the following assertions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every coherent model on every Stone base is a finite clopen
family of constant finite models.
\item The same assertion holds on the single Stonean base
$\beta\mathbb N$.
\item There are only finitely many finite-model isomorphism types at
each prescribed vector of sort cardinalities.
\end{enumerate}
If a structure space is infinite, each orbit under relabelling is
finite, so one can choose a sequence of pairwise nonisomorphic
structures. Its extension to $\beta\mathbb N$ gives a coherent family
with infinitely many stalk isomorphism types.

The condition has two further formulations. First, at every bound on
the sort cardinalities, finitely many symbols determine the labelled
structures and detect all homomorphisms between actual $T$-models
(\cref{thm:finite-detection}). Second, let $D(\mathcal A)$ denote the
discrete condensed category obtained from a small category $\mathcal A$
by finite clopen presentations. The natural comparison gives an equivalence
\begin{equation}
\label{eq:intro-condensed}
D(\FinMod(T))\simeq
\bigl[K\longmapsto\CMod_T(\Sh(K))\bigr]
\end{equation}
precisely when \eqref{eq:condition-F} holds. This formulation proves
invariance under coherent Morita equivalence
(\cref{cor:morita}). For the associated $1$-localic $\infty$-topos,
\eqref{eq:intro-condensed} identifies Haine's coherent condensed
category of points.

For a finite signature there are only finitely many tables on each
finite carrier, regardless of the number of axioms. Infinitely many
new operations may be defined by terms in the finite signature without
changing the number of structures. Independent operations can behave
differently. Over $\{0,1\}^{\mathbb N}$ the coordinate functions give a
family of pairwise nonisomorphic $\mathbb F_2[t_1,t_2,\ldots]$-modules
on one fixed two-element set.

For abelian groups, the finite-bundle description also gives an explicit
calculation of extensions. Write $\CAb(K)$ for the category of finite
locally constant abelian-group sheaves. For $M,N\in\CAb(K)$,
there is a finite locally constant sheaf $\mathscr E^1(M,N)$ with stalks
$\operatorname{Ext}^1_{\mathbb Z}(M_x,N_x)$, and
\begin{equation}
\label{eq:intro-ext}
\operatorname{Ext}^1_{\CAb(K)}(M,N)
\cong\Gamma(K,\mathscr E^1(M,N)).
\end{equation}
Every two-extension admits a comparison over a finite clopen partition
with one whose last short exact factor splits. Gluing these comparisons
proves that $\operatorname{Ext}^n_{\CAb(K)}(M,N)=0$ for $n\ge2$,
although $\CAb(K)$ has no nonzero projective or injective objects. The
calculation respects primary decomposition and pullback in $K$.

\subsection{Relation to earlier work}

The coherent syntactic category and its pretopos completion give the
classical description of models in a topos
\cite{MakkaiReyes1977,MacLaneMoerdijk1992}. The comparison with
geometric morphisms includes all natural transformations
by \cite[Corollary~C.3.6]{Lurie2018}. For the correspondence between
coherent topoi and pretopoi, see \cite[Theorem~1.5 and Remark~1.6]{Haine2019}. Over a Stone base,
this description gives a criterion in terms of the sort sheaves and
primitive relations (\cref{thm:atomic}).

Boolean powers and Boolean products describe clopen variation and
patching of algebraic data
\cite[Chapter~IV, Sections~5 and~8]{BurrisSankappanavar1981}. Knoebel
develops sheaf representations and their categorical formulations in
\cite{Knoebel2012}. In our setting the carriers are finite locally
constant sheaves. The space of tables records how the operations and
relations can still vary on a part where every carrier is constant.

Awodey and Forssell use topological groupoids of models and isomorphisms
in first-order logical duality \cite{AwodeyForssell2013}. Forssell also
uses a topological category of models and homomorphisms to represent
the classifying topos of a regular theory by equivariant sheaves
\cite[\S3]{Forssell2013}. Our object and arrow spaces use finite
carriers and discrete table coordinates. Their continuous families
describe the coherent models over each Stone base. Kanalas studies
coherent interpretations, Boolean-valued models and positive closure
in \cite{Kanalas2022,Kanalas2025,Kanalas2026}. The finiteness question
here concerns the inverse images of coherent objects.

Haine defines the coherent condensed category of points and records
that the global coherent points of the classifying topos of abelian
groups form $\FinAb$ \cite[Warning~0.4]{Haine2026}. The equivalence
\eqref{eq:intro-condensed} identifies the entire coherent condensed
category under condition \eqref{eq:condition-F}. For the theory of
abelian groups, \cref{sec:finite-abelian-extensions} computes extensions
in these model categories over every Stone base.

\section{Coherent syntax and finite sheaves}
\label{sec:foundations}

We work in fixed universes and take all theories and signatures to be small.
We write $\mathbb N=\{1,2,\ldots\}$ and
$\mathbb N_0=\{0,1,2,\ldots\}$. A coherent formula is built from atomic formulas by finite
conjunctions, finite disjunctions, and existential quantification. A coherent
theory is a set of sequents between such formulas. The signature is
finitary and may have infinitely many sorts and symbols. Empty sorts are
allowed. Nonemptiness, when required, is imposed by the coherent sequent
$\top\vdash\exists x_s\,\top$. A model homomorphism commutes with each
operation, including constants, and carries relation tuples to relation
tuples. We write $\Sh(K)$ for the ordinary topos of sheaves of sets on $K$.

A Stone space is a compact Hausdorff space with a basis of clopen subsets.
Equivalently, it is a profinite space. A Stonean space is a Stone space in
which the closure of every open subset is open. The empty space is allowed,
and its finite clopen partition is the empty partition.

\subsection{The syntactic category and its pretopos completion}

Let $\mathcal C_T$ be the coherent syntactic category of $T$. Its objects
are coherent formulas in context, and its arrows are equivalence classes of
$T$-provably functional coherent formulas. Write $\mathcal P_T$ for its
pretopos completion. A pretopos has finite limits, disjoint pullback-stable
finite coproducts, and pullback-stable effective quotients of equivalence
relations. A pretopos functor preserves finite limits, finite coproducts,
and effective epimorphisms. We write $\operatorname{Pretop}(\mathcal P,\mathcal Q)$
for the category of these functors and all natural transformations.

The classifying topos $\mathcal X_T=\Set[T]$ is coherent, and there is an
equivalence
\begin{equation}
\label{eq:pretopos-completion}
\mathcal P_T\simeq\mathcal X_T^{\mathrm{coh}}.
\end{equation}
In an ordinary coherent topos, the coherent objects are the
quasicompact, quasiseparated objects. They form an essentially small
pretopos and generate the topos. Every jointly epimorphic family with
coherent target admits a finite subcover. Formula objects generate $\mathcal P_T$ under finite
limits, finite coproducts, and effective quotients. These facts are part of
the coherent syntactic construction and pretopos completion
\cite{MakkaiReyes1977,MacLaneMoerdijk1992}.

\begin{proposition}
\label{prop:ordinary-models}
For every Grothendieck topos $\mathcal E$, restriction to the syntactic
category and extension to its pretopos completion give natural equivalences
\begin{equation}
\label{eq:ordinary-models}
\Mod_T(\mathcal E)
\simeq\operatorname{Coh}(\mathcal C_T,\mathcal E)
\simeq\operatorname{Pretop}(\mathcal P_T,\mathcal E).
\end{equation}
If $\mathcal E$ is coherent, the full subcategory $\CMod_T(\mathcal E)$
of models whose classifying geometric morphisms are coherent satisfies
\begin{equation}
\label{eq:coherent-models}
\CMod_T(\mathcal E)
\simeq\operatorname{Pretop}(\mathcal P_T,\mathcal E^{\mathrm{coh}}).
\end{equation}
Both statements include all model homomorphisms.
\end{proposition}

\begin{proof}
A model interprets contexts, formula objects, and functional formulas in
$\mathcal E$. The resulting coherent functor preserves finite limits,
finite unions, and images. Conversely, its values on sorts, operation
arrows, and relation subobjects recover the model. The universal property
of pretopos completion gives the second equivalence in
\eqref{eq:ordinary-models}, including natural transformations.
The coherent topology on $\mathcal P_T$ presents $\mathcal X_T$. Its
covering families are generated by finite families
$(P_i\to P)_i$ for which $\coprod_i P_i\to P$ is an effective
epimorphism. Restriction along Yoneda identifies geometric inverse-image
functors $\mathcal X_T\to\mathcal E$ and their natural transformations
with pretopos functors and their natural transformations
\cite[Corollary~C.3.6]{Lurie2018}. A geometric inverse-image functor is
coherent exactly when its restriction to $\mathcal X_T^{\mathrm{coh}}$
lands in $\mathcal E^{\mathrm{coh}}$. This proves
\eqref{eq:coherent-models}. The ordinary coherent-topos/pretopos
equivalence is recalled in \cite[Theorem~1.5 and Remark~1.6]{Haine2019}.
\end{proof}

\begin{remark}
\label{rem:imaginaries}
Objects of $\mathcal P_T$ need not be single formula objects in the
original language. For the one-sorted pure equality theory, $1\amalg1$
belongs to $\mathcal P_T$. Its interpretation in a singleton model has two
elements, whereas any original-language formula in any finite context has
at most one solution in that model. Effective quotients similarly require
imaginary sorts in general. The generation statement preceding
\cref{prop:ordinary-models} is the property used below.
\end{remark}

\subsection{Coherent sheaves on a Stone space}

For a Stone space $K$, put $\Cons(K)=\Sh(K)^{\mathrm{coh}}$. If $U\subseteq K$ is open,
$1_U$ denotes its subterminal sheaf. For a set $A$,
$\underline A_K$ denotes the associated constant sheaf. The clopen
subterminal objects form a coherent generating family of $\Sh(K)$. For a
discrete set $D$, write $\LC(K,D)$ for the set of locally constant maps
from $K$ to $D$.

\begin{lemma}
\label{lem:stone-finite}
For $F\in\Sh(K)$, the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $F$ is coherent.
\item $F$ is locally constant with finite stalks.
\item There is a finite clopen partition $K=\coprod_{i=1}^m U_i$ and
finite sets $A_i$ such that $F|_{U_i}\cong\underline{A_i}_{U_i}$.
\end{enumerate}
These are also equivalent to constructibility in the spectral-space sense.
\end{lemma}

\begin{proof}
Suppose first that $F$ is coherent. Sections over clopen subsets form a
jointly epimorphic family into $F$. Quasicompactness gives an epimorphism
$E=\coprod_{i=1}^n1_{V_i}\twoheadrightarrow F$ with each $V_i$ clopen.
Its kernel pair $R=E\times_F E$ is coherent. For each pair $(i,j)$, the
component
\[
R_{ij}=R\times_{E\times E}(1_{V_i}\times1_{V_j})
\]
is a coherent subterminal object, corresponding to a quasicompact open
subset $W_{ij}\subseteq V_i\cap V_j$. Such an open is closed because
$K$ is Hausdorff. A finite clopen partition generated by all $V_i$ and
$W_{ij}$ makes both $E$ and its equivalence relation $R$ constant. The
effective quotient $F=E/R$ is therefore constant finite on each part.

Conversely, an object as in (iii) is a finite coproduct of clopen
subterminal objects, hence coherent. Condition (iii) implies (ii).
Under (ii), choose clopen trivializing neighbourhoods and a finite subcover
using compactness. The nonempty atoms of their finite Boolean algebra give
(iii). Finally, the quasicompact opens of a Stone space are exactly its
clopens. Thus spectral constructible subsets are clopen, and a finite
constructible stratification with finite locally constant restrictions is
equivalent to (iii).
\end{proof}

\begin{lemma}
\label{lem:maps-finite}
For finite sets $A,B$ there is a natural bijection
\begin{equation}
\label{eq:finite-maps}
\Hom_{\Sh(K)}(\underline A_K,\underline B_K)
\cong\LC(K,\operatorname{Map}(A,B)).
\end{equation}
Every finite diagram in $\Cons(K)$ is represented on one finite clopen
partition by diagrams of finite sets. Finite limits, finite coproducts,
images, and effective quotients are computed on that partition.
\end{lemma}

\begin{proof}
A sheaf map between the displayed constant sheaves is a continuous map
$K\times A\to B$, or equivalently a continuous map from $K$ to the
finite discrete set $\operatorname{Map}(A,B)$. Its fibres are clopen.
First trivialize the finitely many objects of the diagram using
\cref{lem:stone-finite}, and then refine by the fibres of its finitely
many arrow maps. All diagram identities hold pointwise. The listed
constructions agree with their sheaf-theoretic counterparts because
stalk functors preserve finite limits and colimits and are jointly conservative.
\end{proof}

Let $\Partcl(K)$ be the filtered poset of finite clopen partitions,
ordered by refinement. A finer partition repeats an object assigned to
a coarser part. The preceding lemmas give a natural equivalence
\begin{equation}
\label{eq:cons-colimit}
\Cons(K)\simeq
\mathop{2\text{-}\mathrm{colim}}_{\mathcal P\in\Partcl(K)}
\Fin^{\mathcal P}.
\end{equation}
An arrow on the right is a family of finite-set maps on a common
refinement, with two families identified when they agree on a further
refinement. Formula \eqref{eq:finite-maps} proves fullness. Equality of
the induced sheaf maps implies equality on a common refinement, proving
faithfulness. Pullback along $f:L\to K$ replaces the parts $U$ by the
nonempty inverse images $f^{-1}U$.

\begin{proposition}
\label{prop:complemented}
If $F\in\Cons(K)$ and $A\hookrightarrow F$ is a subobject in
$\Sh(K)$, then $A$ is coherent if and only if this subobject has a
complement. Consequently, $\Cons(K)$ is a Boolean pretopos.
\end{proposition}

\begin{proof}
If $A$ is coherent, represent its inclusion on a finite clopen partition
by injections of finite sets, using \cref{lem:maps-finite}. The
complements glue to a complement in $F$. Conversely, a complemented
subobject is classified by a map $F\to1\amalg1$. It is the pullback of
one summand and is coherent by finite-limit closure. Applied to
subobjects internal to $\Cons(K)$, this proves the last assertion.
\end{proof}

\begin{example}
\label{ex:open-subobject}
For $K=\beta\mathbb N$, the open subset $V=\mathbb N$ is not closed.
Thus $1_V\hookrightarrow1_K$ is a subobject of a coherent object whose
domain is not coherent. More generally, a subobject of $\underline A_K$
is specified by opens $U_a\subseteq K$, one for each $a\in A$. Its
\'etal\'e space is $\coprod_{a\in A}U_a$. It is coherent precisely when
each $U_a$ is clopen and only finitely many are nonempty. Indeed, a
coherent sheaf has compact \'etal\'e space by \cref{lem:stone-finite},
so the open summands have finite support and each is compact. Conversely,
a finite coproduct of clopen subterminals is coherent.
\end{example}

\subsection{Formula objects, relations, and parameters}

For a model $M$ and a coherent formula $\varphi(\bar x)$, write
$\sem{\varphi}_M\hookrightarrow M_{\bar x}$ for its interpreted
subobject. Here $M_{\bar x}$ is the finite product of the relevant
sort sheaves, including the terminal object for an empty context.

\Needspace{6\baselineskip}
\begin{theorem}[Atomic criterion]
\label{thm:atomic}
Let $T$ be any finitary coherent theory and let $K$ be a Stone space.
For a model $M\in\Mod_T(\Sh(K))$, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M\in\CMod_T(\Sh(K))$.
\item $\sem{\varphi}_M$ is coherent for every coherent formula in context.
\item Every basic sort sheaf $M_s$ and every primitive relation sheaf
$R^M$ is coherent.
\end{enumerate}
If $T$ is algebraic, condition (iii) requires only the basic sorts.
\end{theorem}

\begin{proof}
By \cref{prop:ordinary-models}, (i) implies (ii). Conversely, the
objects whose images under the model's pretopos functor are coherent form
a full replete subcategory closed under finite limits, finite coproducts,
and effective quotients. Formula objects generate $\mathcal P_T$, so
(ii) implies (i). Taking the formulas $\top(x_s)$ and $R(\bar x)$
shows that (ii) implies (iii).

Assume (iii). Context objects are coherent. An atomic equality is an
equalizer of term maps between coherent objects. A relation applied to
terms is a pullback of the corresponding primitive relation subobject.
Finite conjunctions are finite intersections. A finite disjunction is
the image of a finite coproduct in its common context, and existential
quantification is the image of a projection. The coherent pretopos is
closed under all these operations. Induction on formulas proves (ii).
In an algebraic signature the only atomic formulas are equations.
\end{proof}

\begin{corollary}[Local parameters]
\label{cor:parameters}
The conditions of \cref{thm:atomic} are also equivalent to requiring
that, for every clopen $U\subseteq K$, every coherent formula
$\varphi(\bar x,\bar y)$, and every section $a\in M_{\bar y}(U)$,
the parameter fibre $\sem{\varphi(\bar x,a)}_{M|_U}$ is coherent.
\end{corollary}

\begin{proof}
Work in $\Sh(U)$, with terminal object $1_U$. Restriction to a clopen
subset preserves finite locally constant sheaves. If $M$ satisfies
condition (ii) of \cref{thm:atomic}, the maps in the pullback
\[
\sem{\varphi(\bar x,a)}_{M|_U}
=1_U\times_{M_{\bar y}|_U}\sem{\varphi(\bar x,\bar y)}_M|_U
\]
have coherent domains and codomain, so the fibre is coherent. For the converse,
take $U=K$ and the empty parameter tuple.
\end{proof}

\begin{corollary}
\label{cor:set-models}
For an arbitrary set of sorts, $\CMod_T(\Set)$ consists precisely of
the sortwise finite models. In particular, for finitely many sorts it is
the category $\FinMod(T)$ of finite models and all homomorphisms.
\end{corollary}

\begin{proof}
Coherent objects of $\Set$ are finite sets. A relation in a finite
product of finite sorts is finite. Apply \cref{thm:atomic}.
\end{proof}

\begin{example}
\label{ex:relation-needed}
For the theory with one sort and one unary relation and no axioms, put
$M_s=1_K$ and $R^M=1_V$, where $V\subset K$ is open but not closed.
The sort sheaf is coherent, while the model is not. The relation
condition in \cref{thm:atomic} is therefore necessary.
\end{example}

\section{Continuous families of finite structures}
\label{str:section}

From here through \cref{sec:condensed}, the set $S$ of basic sorts of $T$
is finite unless stated otherwise. The finitary signature $\Sigma$ and
the axiom set may be infinite. A single finite clopen partition now
trivializes all the sort sheaves of a coherent model. On each part the
carriers are fixed, and \cref{thm:atomic} lets us describe continuity
one operation or relation at a time. For an empty context the product of
carriers is a singleton, so the same description includes nullary symbols.

\subsection{The space of structures on a fixed finite carrier}

Let $A=(A_s)_{s\in S}$ be a family of finite sets.  For a finite context
$\bar s=(s_1,\ldots,s_m)$, put $A_{\bar s}=\prod_{j=1}^m A_{s_j}$.  The space
of raw $\Sigma$-structures on $A$ is
\[
 \mathscr R_\Sigma(A)=
 \prod_{\sigma:\bar s\to t}\operatorname{Map}(A_{\bar s},A_t)
 \times
 \prod_{R:\bar s}\mathcal P(A_{\bar s}),
\]
where the products range over symbols of the indicated sorts and every
factor has the finite discrete topology.  An empty factor makes
the entire product empty, as it should when a function symbol has no possible
interpretation.  Write $\operatorname{Str}_T(A)$ for the subspace consisting
of structures satisfying $T$.

\begin{lemma}
\label{str:clopen-satisfaction}
For each coherent formula $\varphi(\bar x)$ and each tuple
$\bar a\in A_{\bar s}$, the set
\[
 \{B\in\mathscr R_\Sigma(A):B\models\varphi(\bar a)\}
\]
is clopen and depends on only finitely many coordinates of
$\mathscr R_\Sigma(A)$.  The structures satisfying one coherent sequent,
or any finite set of coherent sequents, likewise form a clopen subset.
Consequently, $\operatorname{Str}_T(A)$ is a Stone space, possibly empty.
\end{lemma}

\begin{proof}
For a term $t(\bar x)$ of sort $u$ and a fixed tuple $\bar a$, evaluation
defines a continuous map $B\mapsto t^B(\bar a)$ to the finite discrete set
$A_u$.  This follows by induction on terms.  It is immediate for variables.
For $t=\sigma(t_1,\ldots,t_m)$, partition the raw structure space according
to the finitely many possible values of the terms $t_j$.  On each resulting
clopen piece, evaluation of $t$ reads a single entry of the operation table
for $\sigma$.  The induction also shows that only the finitely many symbols
occurring in $t$ are relevant.

An atomic equation therefore has a clopen truth set. For an atomic
relation, fixing the finitely many term values reduces its truth to
membership of one tuple in the relation table. The truth sets
of $\top$ and $\bot$ are the whole space and the empty set.  Conjunction and
finite disjunction give finite intersections and finite unions.  Finally,
\[
 \{B:B\models\exists\bar y\,\psi(\bar a,\bar y)\}
 =\bigcup_{\bar b\in A_{\bar t}}
   \{B:B\models\psi(\bar a,\bar b)\},
\]
a finite union, including the empty union when $A_{\bar t}=\varnothing$.
This proves the assertion for formulas.

The truth set of a sequent
$\varphi(\bar x)\vdash_{\bar x}\psi(\bar x)$ is
\[
 \bigcap_{\bar a\in A_{\bar s}}
 \bigl(\{B:B\not\models\varphi(\bar a)\}
       \cup\{B:B\models\psi(\bar a)\}\bigr),
\]
again a finite intersection of clopen sets.  Thus the axioms of $T$ define
a closed subspace of the product of finite discrete spaces
$\mathscr R_\Sigma(A)$, proving the last assertion.
\end{proof}

\begin{proposition}
\label{str:framed-families}
Let $K$ be profinite.  There is a natural bijection between continuous maps
\[
 K\longrightarrow\operatorname{Str}_T(A)
\]
and coherent $T$-model structures on the specified family of sheaves
$(\underline{A_s}_K)_{s\in S}$.  Here the identifications of the sort sheaves
with these constant sheaves are part of the data.
\end{proposition}

\begin{proof}
A morphism between constant finite sheaves is specified by a continuous
map from $K$ to the finite set of maps between their carriers.  Thus the
function symbols give precisely continuous maps to the operation-table
factors of $\mathscr R_\Sigma(A)$.

For relations, a coherent subobject of $\underline{A_{\bar s}}_K$ is specified
by a continuous map $K\to\mathcal P(A_{\bar s})$. After a finite clopen
refinement the inclusion on each part is represented by a fixed injection
of finite sets. Its image is a fixed subset of $A_{\bar s}$.
Conversely, a continuous map to the finite power set gives a finite clopen
partition and hence a coherent relation subobject.

The product topology says exactly that all symbol interpretations are
continuous separately.  Stalk functors preserve the interpretation of coherent
formulas and jointly detect inclusions of subsheaves.  It follows that a
coherent sequent holds in the sheaf-valued structure if and only if it holds
in every stalk.  Thus the structure is a $T$-model precisely when the map
to $\mathscr R_\Sigma(A)$ lands in $\operatorname{Str}_T(A)$.  When this holds,
the atomic criterion identifies its coherence exactly with the coherence
of the relation subobjects already described.  The construction
commutes with pullback along continuous maps of profinite spaces.
\end{proof}

\begin{proposition}
\label{str:definable-family}
For a coherent formula $\varphi(\bar x)$, the subset
\[
 \mathscr D_\varphi(A)=
 \{(B,\bar a)\in\operatorname{Str}_T(A)\times A_{\bar s}:
     B\models\varphi(\bar a)\}
\]
is clopen.  Its projection to $\operatorname{Str}_T(A)$ is the
\'{e}tal\'{e} space of a coherent sheaf.  If a framed model on $K$ corresponds
to $a:K\to\operatorname{Str}_T(A)$, its interpretation of $\varphi$ is the
pullback of this sheaf along $a$.
\end{proposition}

\begin{proof}
There are finitely many tuples $\bar a\in A_{\bar s}$.  For each of them,
Lemma~\ref{str:clopen-satisfaction} gives a clopen subset of the structure
space on which $\varphi(\bar a)$ holds.  Their products with the singleton
$\{\bar a\}$ form the displayed subset, proving that it is clopen.  Refine
these finitely many truth sets to their Boolean partition.  On each part,
the set of solutions of $\varphi$ is fixed, so the projection there is
a product projection with finite fibre. It therefore represents a coherent
sheaf.  For the last assertion, both sheaves are subobjects of the same
constant context sheaf.  Their stalks agree by the stalkwise semantics of
coherent formulas, and consequently the subobjects agree.
\end{proof}

The partition in \cref{str:definable-family} may depend on the formula. With
infinitely many symbols a structure map can be continuous in every table
coordinate and still have infinite image.

\subsection{A topological category of finite models}

We assemble the labelled finite structures and their homomorphisms into a
topological category. For $\nu=(\nu_s)_{s\in S}\in\mathbb N_0^S$, let
$A^\nu_s=\{0,\ldots,\nu_s-1\}$.  Define the object space of
$\mathfrak M_T$ by
\[
 \operatorname{Ob}(\mathfrak M_T)
 =\coprod_{\nu\in\mathbb N_0^S}\operatorname{Str}_T(A^\nu).
\]
For two vectors $\nu,\mu$, put
$H_{\nu\mu}=\prod_{s\in S}\operatorname{Map}(A^\nu_s,A^\mu_s)$, a finite
discrete set.  Let $\mathscr H_{\nu\mu}$ be the subspace of
\[
 \operatorname{Str}_T(A^\nu)\times
 \operatorname{Str}_T(A^\mu)\times H_{\nu\mu}
\]
consisting of triples $(B,C,h)$ for which $h$ is a homomorphism of
$\Sigma$-structures.  Set
\[
 \operatorname{Ar}(\mathfrak M_T)=
 \coprod_{\nu,\mu}\mathscr H_{\nu\mu}.
\]
Here preservation of a relation requires only the forward implication.

\begin{lemma}
\label{str:topological-category}
Each $\mathscr H_{\nu\mu}$ is a closed Stone subspace of the displayed
product.  Source, target, identity, and composition define a topological
category $\mathfrak M_T$.
\end{lemma}

\begin{proof}
For each function symbol $\sigma:\bar s\to t$ and tuple $\bar a$, impose
\[
 h_t\bigl(\sigma^B(\bar a)\bigr)
 =\sigma^C\bigl(h_{\bar s}(\bar a)\bigr).
\]
For each relation symbol $R$ and tuple $\bar a$, impose
\[
 \bar a\in R^B\quad\Longrightarrow\quad
 h_{\bar s}(\bar a)\in R^C.
\]
Each condition is clopen, since it reads only finitely many entries in
finite tables.  Their possibly infinite intersection is closed.  Source
and target are projections, and the identity map is
$B\mapsto(B,B,\mathrm{id})$.  On a component of the space of composable
pairs, composition is
\[
 ((B,C,h),(C,D,k))\longmapsto(B,D,k\circ h).
\]
It is continuous because composition of the underlying finite sort maps
is a map of finite discrete spaces.  The category axioms hold pointwise.
\end{proof}

Let $\operatorname{Fam}_T(K)$ denote the category whose objects are continuous
maps $a:K\to\operatorname{Ob}(\mathfrak M_T)$ and whose morphisms from $a$ to
$b$ are continuous maps $h:K\to\operatorname{Ar}(\mathfrak M_T)$ satisfying
$s h=a$ and $t h=b$.  Identities and composition are pointwise.

\begin{theorem}[Continuous families]
\label{str:all-families}
For every profinite space $K$, evaluation induces an equivalence
\[
 \operatorname{Fam}_T(K)\simeq\CMod_T(\Sh(K)).
\]
These equivalences are natural, up to the canonical pullback isomorphisms,
in continuous maps of profinite spaces.
\end{theorem}

\begin{proof}
The cardinality-vector map from $\operatorname{Ob}(\mathfrak M_T)$ to the
discrete set $\mathbb N_0^S$ is continuous.  The compact image of $K$ therefore
meets only finitely many cardinality components.  An object $a$ determines
a finite clopen partition $K=\coprod_\nu K_\nu$.  On $K_\nu$, apply
Proposition~\ref{str:framed-families} to the map
$a|_{K_\nu}:K_\nu\to\operatorname{Str}_T(A^\nu)$, and glue the resulting
models over the disjoint partition.  This gives a coherent model.  A
continuous arrow family gives sortwise sheaf maps, and the defining
conditions of $\mathscr H_{\nu\mu}$ make these maps a model homomorphism.

Conversely, let $M$ be coherent.  Each sort sheaf has a finite clopen
trivialization.  Since $S$ is finite, a common refinement trivializes all
sorts simultaneously.  Choose bijections between their finite carriers
and the corresponding $A^\nu_s$.  On each piece,
Proposition~\ref{str:framed-families} produces a continuous structure map.
Their disjoint union is an object of $\operatorname{Fam}_T(K)$ whose
evaluation is isomorphic to $M$.

To prove full faithfulness, take two continuous object families.  Refine
their cardinality partitions together.  On a resulting piece with vectors
$\nu,\mu$, a morphism between the evaluated models is a family of sortwise
maps between constant finite sheaves, hence a continuous map to
$H_{\nu\mu}$.  It is a model homomorphism precisely when its stalk maps
preserve every symbol, equivalently when the resulting triple lands in
$\mathscr H_{\nu\mu}$.  This is exactly a continuous arrow family, uniquely
determined by the sheaf morphism.  The argument includes noninvertible
homomorphisms.

For $f:L\to K$, pullback on families is precomposition with $f$.  Pullback
of the evaluated sheaves restricts each carrier partition to its nonempty
inverse images and pulls back the operation and relation tables.  These
constructions agree canonically, and the identifications respect identities
and composition of base maps.
\end{proof}

\begin{remark}
\label{str:labels}
Changing labels on a fixed carrier $A$ is governed by the finite group
$G_A=\prod_{s\in S}\operatorname{Sym}(A_s)$.  The subgroupoid of invertible
arrows in the corresponding component is its action groupoid on
$\operatorname{Str}_T(A)$.  Passing only to the orbit set would discard
automorphisms.  The full topological category above also retains the
noninvertible homomorphisms required by $\CMod_T(\Sh(K))$.
\end{remark}

More explicitly, fix a cardinality vector $\nu$ and consider coherent models whose
sorts have those cardinalities at every point of $K$.  Their maximal
subgroupoid is equivalent to the action groupoid
\[
 \operatorname{Cont}(K,\operatorname{Str}_T(A^\nu))
 \mathbin{/\mkern-6mu/}
 \operatorname{Cont}(K,G_{A^\nu}),
\]
where a continuous permutation family acts by transport of structure.
To see that every such model admits the required global labels, first
trivialize its finitely many sort sheaves on a common finite clopen
partition.  On every part, the carrier of sort $s$ has cardinality
$\nu_s$, so choose a bijection with $A^\nu_s$.  Since the parts are
disjoint, the resulting local identifications glue to a global
identification with $\underline{A^\nu_s}_K$.  Two choices differ by a
continuous family of permutations.  Conversely, any isomorphism of the
resulting models is exactly such a permutation family carrying one
structure map to the other.

\section{Finite partitions and finite detection}
\label{sec:finite-partitions}

We call a model over $K$ a \emph{finite model bundle} if some finite
clopen partition of $K$ makes it isomorphic on each part to a constant
finite $T$-model.

\subsection{The finite-partition criterion}

\begin{definition}
\label{str:finite-condition}
We say that $T$ satisfies the \emph{finite structure condition} if
$\operatorname{Str}_T(A)$ is finite for every family $A$ of finite carriers.
\end{definition}

For any $T$ under the standing finite-sort assumption, finite model bundles
give a fully faithful functor
\[
 \FinBund_T(K):=\mathop{2\text{-}\mathrm{colim}}_{\mathcal P\in\Partcl(K)}
       \FinMod(T)^{\mathcal P}
 \longrightarrow\CMod_T(\Sh(K)).
\]
Indeed, a constant finite model is coherent by the atomic criterion, and
a morphism between two such models is a continuous map into the finite set
of sortwise maps satisfying the homomorphism conditions.  This last set
remains finite when the signature is infinite.  Its maps become constant
on finite clopen refinements, proving full faithfulness.  The issue is
therefore essential surjectivity.

\begin{lemma}
\label{str:individual-finite}
A coherent $T$-model $M$ on a profinite base $K$ is a finite model
bundle if and only if its stalks represent finitely many isomorphism
classes. These conditions are also equivalent to finiteness of the
image of a representing family $K\to\operatorname{Ob}(\mathfrak M_T)$
from \cref{str:all-families}.
\end{lemma}

\begin{proof}
A finite model bundle plainly has only finitely many stalk isomorphism
classes.  Suppose the latter condition holds, and choose a representing
object family.  Within any fixed cardinality component, a model
isomorphism class contains at most $|G_{A^\nu}|$ labelled structures.
Finitely many isomorphism classes therefore allow only finitely many
values of the object family.  A continuous map with finite image in a
Hausdorff space has discrete image and hence clopen fibres. These fibres
give the required finite partition. The argument also shows that
finite image is independent of the chosen representing family.
\end{proof}

We can now ask when the theory forces every continuous family to have
only finitely many stalk isomorphism types.

\begin{theorem}[Finite partitions]
\label{str:finite-bundle-criterion}
The following conditions are equivalent.
\begin{enumerate}
\item For every profinite $K$, every coherent $T$-model over $\Sh(K)$ is
constant, with finite carriers, on a finite clopen partition.
\item The same statement holds for every extremally disconnected profinite
$K$.
\item Every coherent $T$-model over $\Sh(\beta\mathbb N)$ is constant, with
finite carriers, on a finite clopen partition of $\beta\mathbb N$.
\item The theory $T$ satisfies the finite structure condition.
\item For each finite cardinality vector, there are only finitely many
isomorphism classes of $T$-models with that vector.
\end{enumerate}
Under these conditions, the displayed finite-bundle functor is an
equivalence for every profinite $K$, naturally under base change.
\end{theorem}

\begin{proof}
The first condition implies the second, and the second implies the third,
since $\beta\mathbb N$ is the Stone space of the complete Boolean algebra
$\mathcal P(\mathbb N)$ and hence is extremally disconnected.  For a fixed carrier $A$, the
orbits of the finite group $G_A$ on $\operatorname{Str}_T(A)$ are precisely
the isomorphism classes with that carrier vector.  Each orbit has at most
$|G_A|$ elements.  Thus the fourth and fifth conditions are equivalent.

Assume the fourth condition.  In Theorem~\ref{str:all-families}, the image of
a compact base meets finitely many carrier components, each of which is
now finite discrete.  The object map consequently has finite image and
clopen fibres.  Its evaluation is a finite model bundle, proving the first
condition.

For the converse from the third condition, suppose that
$X=\operatorname{Str}_T(A)$ is infinite for some $A$.  Since every
$G_A$-orbit is finite, choose a sequence $(B_n)_{n\geq1}$ of pairwise
nonisomorphic structures in $X$.  The map $n\mapsto B_n$ from the discrete
space $\mathbb N$ to the compact Hausdorff space $X$ extends continuously to
\[
 q:\beta\mathbb N\longrightarrow X.
\]
By Proposition~\ref{str:framed-families}, the pullback of the tautological
structure along $q$ is a coherent model with constant carriers $A$ over
$\beta\mathbb N$.  Its principal stalks are the pairwise nonisomorphic
models $B_n$.  It therefore cannot be a finite model bundle, contrary to
the third condition.  This proves the fourth condition.  The final assertion combines
essential surjectivity with the full faithfulness above and the base-change
compatibility of Theorem~\ref{str:all-families}.
\end{proof}

\begin{corollary}
\label{str:finite-signature}
\label{thm:finite-model-bundle-classification}
If $T$ has finitely many basic sorts, function symbols, and relation
symbols, then
\[
 \FinBund_T(K)\simeq\CMod_T(\Sh(K))
\]
for every profinite $K$.  No finiteness assumption on the axiom set is
required.
\end{corollary}

\begin{proof}
For fixed finite carriers, the raw structure space is a finite product of
finite sets.  Its subset $\operatorname{Str}_T(A)$ is therefore finite, so
Theorem~\ref{str:finite-bundle-criterion} applies.
\end{proof}

An infinite signature can also satisfy the criterion. For example, adding
infinitely many function symbols, each equated by $T$ with a term in a
fixed finite signature, introduces no additional choices of finite
structure.  The finite structure condition records the actual choices
permitted by the theory.

\subsection{Detection by finite reducts}

The criterion admits a finite-language formulation at each bound on the
carriers. A subsignature below retains all basic sorts and some of the
function and relation symbols. For a vector $b\in\mathbb N_0^S$, let
$\FinMod_{\leq b}(T)$ be the full category of finite models $A$ satisfying
$|A_s|\leq b_s$ for every sort $s$.

\begin{theorem}[Finite reducts]
\label{thm:finite-detection}
For a theory with finitely many sorts, the finite structure condition is
equivalent to the following property. For each $b\in\mathbb N_0^S$,
there is a finite subsignature $\Sigma_b$ such that the reduct functor
\[
\FinMod_{\leq b}(T)\longrightarrow\Mod_{\Sigma_b}(\Set)
\]
is fully faithful. For every such subsignature and every specified
carrier $A^\nu$ with $\nu\leq b$, the map taking a
$T$-structure to its $\Sigma_b$-reduct is injective.
\end{theorem}

\begin{proof}
Assume the finite structure condition. There are finitely many vectors
$\nu\leq b$, and each set $\operatorname{Str}_T(A^\nu)$ is finite.
Consider all triples $(B,C,h)$ where $B,C$ are structures on these
standard carriers and $h$ is a family of sortwise maps. There are only
finitely many triples. Whenever $h$ fails to be a model homomorphism,
choose a function or relation symbol witnessing that failure. Such a
witness exists by the definition of a homomorphism. Take $\Sigma_b$ to
consist of the sorts and these witnesses. A sortwise map between the chosen models preserves this
finite subsignature if and only if it is a $T$-homomorphism. Relabelling
the carriers gives the same conclusion for all objects of
$\FinMod_{\leq b}(T)$. Forgetting structure is faithful, so the reduct
functor is fully faithful.

To see both the injectivity assertion and the converse, let $\Sigma_b$
be any such fully faithful reduct signature and fix carriers $A$ with
$|A_s|\le b_s$ for every $s$. If two $T$-structures
on $A$ have the same reduct, the identity sort maps are homomorphisms in
both directions between their reducts. Fullness implies that these same
identity maps are $T$-homomorphisms in both directions. Their function
tables coincide, and preservation of relations in both directions makes
their relation tables equal. Thus the structures are identical. There
are only finitely many reducts on $A$ in the finite signature $\Sigma_b$, so
$\operatorname{Str}_T(A)$ is finite.
\end{proof}

The theorem concerns reducts of actual $T$-models. Its conclusion is a
fully faithful description of this category at a prescribed cardinality
bound. For a coherent family on a compact base, the underlying sort
sheaves provide such a bound. Under the finite structure condition, a
single finite set of symbols consequently detects both the model
structures and all homomorphisms occurring in that family. The set of
symbols may depend on the cardinality bound.

\subsection{Two failures of a common finite partition}

\begin{example}[Infinitely many named elements]
\label{str:infinite-constants}
Let $T$ have one sort, constants $0,1,c_1,c_2,\ldots$, and no axioms.  On
$K=\beta\mathbb N$, take the constant sort sheaf $\underline{\{0,1\}}_K$,
interpret the first two constants by their indicated distinct values, and
set
\[
 c_n=\mathbf 1_{\{n\}}:K\longrightarrow\{0,1\}.
\]
Each singleton $\{n\}$ is clopen, so these are valid sections.  The model
is coherent because its single sort sheaf is coherent.  At a principal
point $n$, precisely $c_n$ among the $c_j$ has value $1$. At a nonprincipal
point every $c_j$ has value $0$.  An isomorphism must fix the named elements
$0$ and $1$, and hence must be the identity on the carrier.  The principal
stalks are therefore pairwise nonisomorphic.  This coherent model admits
no finite clopen partition into constant models, even though the base is
Stonean and the underlying sort is globally constant.
\end{example}

\begin{example}[Infinitely many independent sorts]
\label{str:infinite-sorts}
To see the separate role of finitely many sorts, let $T$ have sorts
$S_1,S_2,\ldots$ and no other symbols or axioms. There is then exactly
one structure on each specified family of carriers. Put $K=\{0,1\}^{\mathbb N}$
and $U_n=\{x:x_n=1\}$.  Interpret $S_n$ by the finite locally constant
sheaf whose \'{e}tal\'{e} space is
\[
 (K\times\{0\})\amalg(U_n\times\{1\})\longrightarrow K.
\]
Every sort is coherent.  Every coherent formula involves only finitely
many sorts, so the atomic criterion, which does not require finitely many
sorts, shows that the model is coherent.  Its stalk at $x$ has sort
cardinalities $(1+x_n)_{n\geq1}$.  Distinct points thus give nonisomorphic
models.  No finite clopen partition can make the entire model constant,
although each individual sort has a two-piece trivialization. To obtain a
Stonean example, extend a dense sequence in $K$ to a continuous map
$\beta\mathbb N\to K$. Its image is compact and contains the dense
sequence, so it is surjective. The pullback still has infinitely many
stalk cardinality vectors.
\end{example}

\section{Condensed categories and change of presentation}
\label{sec:condensed}

\subsection{The locally constant condensed category}

For a small category $\mathcal A$ and a Stone space $K$, define
\begin{equation}
\label{eq:discrete-condensed}
D(\mathcal A)(K)=
\mathop{2\text{-}\mathrm{colim}}_{\mathcal P\in\Partcl(K)}
\mathcal A^{\mathcal P}.
\end{equation}
Objects and arrows are given by finite clopen presentations and common
refinements, as in \eqref{eq:cons-colimit}. Inverse images of parts define
pullback along continuous maps. Refining by the two summands gives
\[
D(\mathcal A)(K\amalg L)
\simeq D(\mathcal A)(K)\times D(\mathcal A)(L),
\qquad D(\mathcal A)(\varnothing)\simeq *.
\]
We regard an ordinary category as an $\infty$-category by its nerve
whenever it occurs as the value of a condensed $\infty$-category.
We can compute \eqref{eq:discrete-condensed} by the ordinary filtered
colimit, identifying presentations that agree after refinement. Any
finite string of composable arrows is represented on one partition,
and equality of such strings is detected on a further refinement.
Thus the nerve of this model is degreewise the filtered colimit of
the nerves and represents their colimit in $\mathrm{Cat}_\infty$.
Restriction to extremally disconnected profinite
spaces gives a condensed category in the finite-product formulation of
\cite[Notation~2.4]{Haine2026}.

This construction is the discrete condensed category associated with
$\mathcal A$. Let $j:\Fin^{\mathrm{op}}\hookrightarrow
\mathrm{Extr}^{\mathrm{op}}$ be the inclusion, where $\mathrm{Extr}$
denotes the category of Stonean spaces. In the indexing category for
$\operatorname{Lan}_j$ at $K$, finite surjective quotients $K\twoheadrightarrow I$
form a cofinal subcategory. Indeed, for $u:K\to I$, its image quotient
$K\twoheadrightarrow u(K)$ is initial among the surjective refinements
of $u$. In fact, any $q:K\twoheadrightarrow J$ through which $u$ factors
induces a unique map $J\to u(K)$ over $I$. Up to relabelling, these
quotients are precisely finite clopen partitions, ordered by refinement.
Thus \eqref{eq:discrete-condensed} is the
left Kan extension of $I\mapsto\mathcal A^I$. For a
finite-product-preserving functor on extremally disconnected spaces,
its value on a finite set $I$ is the $I$-fold product of its value on a
point. The left Kan extension property then shows that $D$ is left
adjoint to evaluation at a point, and $D(\mathcal A)(*)\simeq\mathcal A$.
This agrees with the usual discrete condensed construction
\cite{Asgeirsson2022}.

Put $\mathscr M_T(K)=\CMod_T(\Sh(K))$. In applying $D$ we use the
equivalent small category of finite models on the standard carriers
$A^\nu$. Clopen restriction identifies
models over $K\amalg L$ with pairs of models, so this also defines a
condensed category on Stonean test spaces. The functor assigning a
constant sheaf model to a finite model and gluing over disjoint clopen
parts gives a natural comparison
\begin{equation}
\label{eq:comparison}
\eta_T:D(\FinMod(T))\longrightarrow\mathscr M_T.
\end{equation}
Under the finite-sort assumption this comparison is fully faithful at
every Stone space, by the description of finite-model homomorphisms in
\cref{str:finite-bundle-criterion}.

\begin{theorem}[The condensed comparison]
\label{thm:condensed-classification}
For a coherent theory with finitely many sorts, $\eta_T$ is an
equivalence of condensed categories if and only if $T$ satisfies the
finite structure condition. It suffices that $\eta_T(\beta\mathbb N)$
be an equivalence. When these conditions hold,
\begin{equation}
\label{eq:condensed-main}
\mathscr M_T\simeq D(\FinMod(T)).
\end{equation}
The equivalence extends naturally to all Stone spaces.
\end{theorem}

\begin{proof}
For $f:L\to K$, both sides of \eqref{eq:comparison} pull a constant
model on $U$ back to the same constant model on $f^{-1}U$, discarding
empty parts. These identifications commute with refinement and with
composition of base maps, proving the required naturality of $\eta_T$.
By \cref{str:finite-bundle-criterion}, the finite structure condition
makes each component an equivalence. An equivalence of condensed
categories is an equivalence on every test space, hence on
$\beta\mathbb N$. Essential surjectivity at that single space implies
the finite structure condition by the same theorem.
\end{proof}

Finite-model categories in this statement are idempotent complete. To
split an idempotent homomorphism, take its image on every sort and
restrict the relations. Inclusion and retraction are model homomorphisms.
If a coherent antecedent holds in the image, it holds in the original
model. Applying the retraction to the consequent shows that the image
satisfies every axiom. Its carriers remain finite. Idempotents in
$D(\FinMod(T))(K)$ are represented on a common finite clopen partition
and split on its parts. Thus \eqref{eq:condensed-main} also respects the
idempotent-complete targets used for coherent condensed points.

\subsection{Coherent Morita equivalence}

The comparison \eqref{eq:comparison} has an intrinsic formulation using
$\CMod_T(\Set)$ in place of $\FinMod(T)$. By
\cref{cor:set-models}, these categories agree when the sort set is finite.

\begin{corollary}
\label{cor:morita}
Let $T$ and $T'$ be coherent theories with finitely many sorts, and
suppose their classifying topoi are equivalent. Then $T$ satisfies the
finite structure condition if and only if $T'$ does.
\end{corollary}

\begin{proof}
An equivalence of classifying topoi preserves coherent objects and
induces an equivalence $\mathcal P_T\simeq\mathcal P_{T'}$ of pretopoi.
Precomposition therefore gives equivalences of coherent-model categories
in every coherent target topos, naturally under inverse images of
coherent geometric morphisms. The equivalences
commute with the constant-sheaf inverse image $\Set\to\Sh(K)$ and with
restriction to clopen components. They consequently identify the two
natural comparisons
\[
D(\CMod_T(\Set))\longrightarrow\mathscr M_T,
\qquad
D(\CMod_{T'}(\Set))\longrightarrow\mathscr M_{T'}.
\]
One is an equivalence if and only if the other is. Apply
\cref{thm:condensed-classification}.
\end{proof}

Thus the labelled spaces $\operatorname{Str}_T(A)$ depend on the chosen
sorts, while their finiteness for every finite $A$ can be read from the
classifying topos.

\subsection{Comparison with coherent categories of points}

To relate the ordinary constructions to Haine's notation, let
$\mathcal X_T^\infty$ be the $1$-localic $\infty$-topos associated with
the ordinary classifying topos $\mathcal X_T$. If a site with finite
limits presents $\mathcal X_T$ by sheaves of sets, the same site with
sheaves of spaces presents $\mathcal X_T^\infty$. Its $0$-truncated
subcategory is $\mathcal X_T$. Apply \cite[Lemma~6.4.5.6]{Lurie2009}
with $n=1$, the coherent site $\mathcal P_T$, and the $\infty$-topos
$\Sh(K;\mathrm{Spc})$. Restriction to $0$-truncated objects identifies
geometric morphisms from $\Sh(K;\mathrm{Spc})$ to $\mathcal X_T^\infty$
with those from $\Sh(K)$ to $\mathcal X_T$, including transformations
of direct images. Passing from direct images to inverse images reverses
natural transformations on both sides. The resulting comparison therefore
retains all transformations of inverse images. Coherence of the
corresponding ordinary and higher morphisms agrees by
\cite[Proposition~2.11]{Haine2019}.

With $N$ denoting the ordinary nerve, Haine's definition of coherent
points and the classifying property in \cref{prop:ordinary-models} now
give, for every Stonean $K$, a natural equivalence
\cite[Example~0.2 and Definition~2.10]{Haine2026}
\[
\Pt^{\mathrm{coh}}(\mathcal X_T^\infty)(K)
\simeq N\bigl(\CMod_T(\Sh(K))\bigr).
\]
In particular, under the finite structure condition,
\begin{equation}
\label{eq:haine-discrete}
\Pt^{\mathrm{coh}}(\mathcal X_T^\infty)
\simeq D(\FinMod(T)).
\end{equation}
All calculations on the right use ordinary pretopoi. In the higher
comparison, the ordinary coherent objects correspond to the
$0$-truncated coherent objects. The truncated coherent $\infty$-pretopos
can also contain objects in positive homotopy degrees. For example, the
one associated with $\Set$ is the $\infty$-category of $\pi$-finite spaces
\cite[Example~2.17]{Haine2019}.

\section{Extensions of finite abelian-group bundles}
\label{sec:finite-abelian-extensions}

Let $K$ be a profinite space.  Write $\CAb(K)$ for the full subcategory of
$\Ab(\Sh(K))$ consisting of sheaves whose underlying sheaf of sets is
coherent.  Equivalently, these are the coherent models of the algebraic
theory of abelian groups.  Throughout this section, $\operatorname{Ext}^n$
in an abelian category denotes Yoneda extensions.

\begin{proposition}
\label{prop:finite-abelian-exactness}
The category $\CAb(K)$ is abelian, and its inclusion into
$\Ab(\Sh(K))$ is exact.  Every finite diagram in $\CAb(K)$ becomes a diagram
of constant finite abelian groups on a common finite clopen partition.
Kernels, cokernels, and finite direct sums are computed on such a partition.
Moreover, $\CAb(K)$ is closed under extensions in $\Ab(\Sh(K))$.
\end{proposition}

\begin{proof}
The finite-model-bundle classification of
\cref{thm:finite-model-bundle-classification} applies to the usual
finite signature for abelian groups.  After trivializing finitely many
objects, a morphism between two constant finite group sheaves is a locally
constant map into their finite set of group homomorphisms.  Its fibres give
a finite clopen refinement.  This proves the assertion about finite
diagrams.  On each part, the kernel and cokernel are the constant sheaves
associated with the corresponding finite-group kernel and cokernel.
These are also the ambient sheaf kernel and cokernel, as can be checked
on stalks.  Finite direct sums have the same description.  The canonical
map from coimage to image is consequently an isomorphism, proving
abelianness and exactness of the inclusion.

For extension closure, consider an ambient exact sequence
$0\to N\to E\to M\to0$ with $M,N\in\CAb(K)$.
Near any point, trivialize $M$ and $N$ with finite fibres $A$ and $B$.
The epimorphism $E\to M$ locally lifts each of the finitely many constant
sections indexed by $A$.  Intersecting these finitely many neighbourhoods
and taking a smaller clopen neighbourhood gives simultaneous lifts
$e_a$, $a\in A$.  Translation by these lifts identifies the underlying
sheaf of $E$ there with $\underline{B\times A}$.  Compactness supplies a
finite clopen partition of such neighbourhoods.  Thus $E\in\CAb(K)$.
\end{proof}

\subsection{The sheaf of first extension groups}

For finite abelian groups $A,B$, every abelian-group extension of $A$ by
$B$ has finite middle group.  Hence the inclusion $\FinAb\hookrightarrow\Ab$
induces the isomorphism
\[
\operatorname{Ext}^1_{\FinAb}(A,B)
\cong \operatorname{Ext}^1_{\mathbb Z}(A,B).
\]
These groups are finite.  Indeed, a decomposition
$A\cong\bigoplus_{j=1}^{r}\mathbb Z/n_j\mathbb Z$ gives
\[
\operatorname{Ext}^1_{\mathbb Z}(A,B)
\cong\bigoplus_{j=1}^{r}B/n_jB.
\]
For a cyclic summand this is the cokernel of multiplication by $n_j$
on $B$, as one sees from the resolution
$0\to\mathbb Z\xrightarrow{n_j}\mathbb Z\to\mathbb Z/n_j\mathbb Z\to0$.

For $M,N\in\CAb(K)$, define a finite locally constant sheaf of abelian
groups $\mathscr E^1(M,N)$ as follows.  On any clopen piece where
$M\cong\underline A$ and $N\cong\underline B$, use the constant sheaf
with fibre $\operatorname{Ext}^1_{\mathbb Z}(A,B)$. If new labels are
obtained from the old ones by isomorphisms $u:A\to A'$ and $v:B\to B'$,
the new coordinate of a class $e$ is $v_*(u^{-1})^*e$. Changes of
labels are locally constant, so this rule defines isomorphisms of
sheaves on overlaps. They satisfy the cocycle condition by functoriality
of pullback and pushout of extensions, and they determine
$\mathscr E^1(M,N)$ independently of the chosen presentation.  In
particular,
\[
\mathscr E^1(M,N)_x
\cong\operatorname{Ext}^1_{\mathbb Z}(M_x,N_x).
\]

\begin{theorem}[First extensions]
\label{thm:finite-bundle-ext-one}
There is a natural isomorphism of abelian groups
\[
\operatorname{Ext}^1_{\CAb(K)}(M,N)
\xrightarrow{\ \sim\ }
\Gamma\bigl(K,\mathscr E^1(M,N)\bigr).
\]
For constant finite group sheaves, this specializes to
\[
\operatorname{Ext}^1_{\CAb(K)}(\underline A,\underline B)
\cong
\LC\bigl(K,\operatorname{Ext}^1_{\mathbb Z}(A,B)\bigr).
\]
The first extension group also agrees with that computed in
$\Ab(\Sh(K))$.
\end{theorem}

\begin{proof}
Given an extension $0\to N\to E\to M\to0$ in $\CAb(K)$, choose a common
finite clopen partition on which its entire diagram is constant.
Its finite-group extension class on each part gives a section of
$\mathscr E^1(M,N)$.  Refinement and isomorphism of extensions preserve
this section.  The construction is additive because Baer sums are formed
using finite direct sums, pullbacks, and pushouts, all computed on common
refinements.

Conversely, a section of $\mathscr E^1(M,N)$ becomes constant on a finite
clopen refinement of a partition trivializing $M,N$.  Choose a finite-group
extension representing its value on each part and glue these extensions
over the disjoint clopen partition.  This proves surjectivity.  If two
extensions determine the same section, trivialize both diagrams on a
common partition.  On every nonempty part, their extension classes agree,
so there is an isomorphism of finite-group extensions fixing both
endpoints.  These isomorphisms glue, proving injectivity.  Pullbacks and
pushouts establish naturality in the two variables.

The assertion about ambient first extensions follows from
\cref{prop:finite-abelian-exactness}: every ambient extension has coherent
middle object, and the subcategory is full.
\end{proof}

For a cyclic quotient the formula becomes
\[
\operatorname{Ext}^1_{\CAb(K)}
(\underline{\mathbb Z/n\mathbb Z},\underline B)
\cong\LC(K,B/nB).
\]
In particular, take $K=\beta\mathbb N$, $n=p$ prime, and $B=\mathbb F_p$.
Every function $\mathbb N\to\mathbb F_p$ has a unique continuous
extension to $\beta\mathbb N$. Restriction therefore identifies the
global extension group with the infinite product $\prod_{j\ge1}\mathbb F_p$.

\subsection{Vanishing of higher Yoneda extensions}

For a point, higher vanishing also follows by primary decomposition from
Brion's homological dimension formula for finite abelian $p$-groups
with a continuous group action, applied to the trivial acting group
\cite[Lemma~3.10]{Brion2019}. We give a lifting construction in
$\FinAb$ whose diagrams can be glued over a clopen partition of $K$.

\begin{lemma}
\label{lem:finite-extension-lifting}
Let $H\subseteq B$ be finite abelian groups.  Every extension
$0\to N\to E\to H\to0$ of finite abelian groups is the pullback of an
extension $0\to N\to G\to B\to0$ with $G$ finite.
\end{lemma}

\begin{proof}
Choose a surjection $q:F\to B$ with $F$ a free abelian group of finite
rank, and set $R=\ker(q)$ and $L=q^{-1}(H)$.
The subgroup $L\subseteq F$ is free.  Lifting a basis of $L$ to $E$
gives a homomorphism $\sigma:L\to E$ lifting $q|_L:L\to H$.
For $r\in R$, the element $\sigma(r)$ lies in $N$. Write
$\alpha:R\to N$ for this homomorphism.  Put
\[
G=(N\oplus F)/\{(-\alpha(r),r):r\in R\}.
\]
The inclusion of $N$ and projection to $F/R=B$ give an exact sequence
$0\to N\to G\to B\to0$.  In particular $|G|=|N||B|$, so $G$ is finite.
The inverse image of $H$ is the quotient of $N\oplus L$ by the same
relation subgroup.  The map $(n,l)\mapsto n+\sigma(l)$ identifies this
quotient with $E$, compatibly with $N$ and $H$.
\end{proof}

\begin{lemma}
\label{lem:finite-abelian-higher-ext}
For finite abelian groups $A,N$ and every $n\geq2$,
$\operatorname{Ext}^n_{\FinAb}(A,N)=0$.
\end{lemma}

\begin{proof}
Consider a two-extension
\[
0\longrightarrow N\longrightarrow E
\xrightarrow{d}B\xrightarrow{q}A\longrightarrow0,
\]
and set $H=\ker(q)$.  By \cref{lem:finite-extension-lifting}, the
extension of $H$ by $N$ is the restriction of an extension
$0\to N\to G\xrightarrow{\pi}B\to0$ with $G$ finite.  Identify
$E$ with $\pi^{-1}(H)$ and write $j:E\hookrightarrow G$.
There is a morphism of two-extensions from the displayed sequence to
\[
0\longrightarrow N\longrightarrow G
\xrightarrow{g\mapsto(\pi(g),0)}B\oplus A
\xrightarrow{\operatorname{pr}_2}A\longrightarrow0,
\]
whose middle maps are $j$ and $b\mapsto(b,q(b))$, and whose endpoint
maps are identities. The latter two-extension represents zero because its
last short exact factor is split. This proves degree-two vanishing by a
diagram entirely in $\FinAb$.  Every longer Yoneda extension factors
as a product of short extensions through its finite intermediate images.
Grouping two adjacent factors and applying degree-two vanishing proves
the assertion for all $n\geq2$.
\end{proof}

\begin{theorem}[Higher extensions]
\label{thm:finite-bundle-hereditary}
For every profinite $K$, all $M,N\in\CAb(K)$, and all $n\geq2$,
\[
\operatorname{Ext}^n_{\CAb(K)}(M,N)=0.
\]
\end{theorem}

\begin{proof}
An extension diagram has finitely many terms and arrows, and therefore
becomes a diagram of finite abelian groups on a common finite clopen
partition.  For a two-extension, the construction in
\cref{lem:finite-abelian-higher-ext} gives, on each part, a morphism to
a two-extension with split last factor.  Gluing these finitely many
diagrams gives the same equivalence in $\CAb(K)$, together with a global
splitting of the last factor.  Consequently every two-extension is zero.
The factorization of a longer extension through its images takes place
in the abelian category $\CAb(K)$, so grouping adjacent factors finishes
the proof.
\end{proof}

\subsection{Base change and primary components}

Let $f:L\to K$ be a continuous map of profinite spaces.  Inverse image
restricts to an exact functor $f^*:\CAb(K)\to\CAb(L)$, as is immediate
on finite clopen presentations.  The local definition of the extension
sheaf gives a canonical isomorphism
\[
f^*\mathscr E^1(M,N)
\cong\mathscr E^1(f^*M,f^*N).
\]
Under \cref{thm:finite-bundle-ext-one}, pullback of Yoneda extensions
is precisely pullback of global sections along this isomorphism.
For constant endpoints it sends a locally constant extension-class map
$c$ to $c\circ f$.  This compatibility follows directly by pulling back
the finite diagrams representing extensions.

\begin{corollary}
\label{cor:finite-bundle-splittings}
An extension in $\CAb(K)$ splits if and only if its sequence on every
stalk splits.  The zero object is the only projective object of
$\CAb(K)$ and the only injective object of $\CAb(K)$.
\end{corollary}

\begin{proof}
For the first assertion, the extension class corresponds to a section
of $\mathscr E^1(M,N)$.  Its germ is zero at every point precisely when
the stalk extension splits.  A section whose every germ is zero is zero,
so the original extension splits.  Concretely, a common finite clopen
presentation makes each extension constant, and finite-group splittings
on the pieces glue to a global splitting.

Now let $M$ be a nonzero object.  Choose a nonempty clopen subset $U$
on which $M$ is constant with a nonzero finite group $A$.  Choose a prime
$p$ dividing $|A|$, and let $P$ be constant with value $\mathbb F_p$ on
$U$ and zero on $K\setminus U$.  The finite-group calculations give
\[
\operatorname{Ext}^1_{\mathbb Z}(\mathbb F_p,A)=A/pA\ne0,
\qquad
\operatorname{Ext}^1_{\mathbb Z}(A,\mathbb F_p)\ne0.
\]
For the second inequality, a cyclic primary summand of $A$ of order
$p^r$ contributes $\mathbb F_p$ to the displayed decomposition of first
extension groups.  A constant nonzero class on $U$, extended by zero
on its clopen complement, gives nonzero elements of
$\operatorname{Ext}^1_{\CAb(K)}(P,M)$ and
$\operatorname{Ext}^1_{\CAb(K)}(M,P)$, respectively.  Thus $M$ is neither
injective nor projective.
\end{proof}

On any nonempty clopen subset, the cyclic extension
$0\to\mathbb Z/p\mathbb Z\to\mathbb Z/p^2\mathbb Z
\to\mathbb Z/p\mathbb Z\to0$ gives a nonsplit extension of constant
sheaves. Extending by zero to the complement gives a nonsplit
extension over $K$.

\begin{corollary}
\label{cor:finite-bundle-primary}
Every $M\in\CAb(K)$ has a canonical finite primary decomposition
\[
M\cong\bigoplus_p M_{(p)}.
\]
Morphisms preserve these summands.  For $p\ne q$,
\[
\operatorname{Hom}(M_{(p)},N_{(q)})=0,
\qquad
\operatorname{Ext}^1_{\CAb(K)}(M_{(p)},N_{(q)})=0.
\]
Consequently first extension groups decompose as the direct sum of their
same-prime contributions.  These decompositions commute with base change.
\end{corollary}

\begin{proof}
Choose a finite clopen presentation of $M$ and an integer $d>0$
annihilating all its finite fibres.  For each prime $p\mid d$, put
$M_{(p)}=\ker(p^{v_p(d)}:M\to M)$.  The ordinary primary decompositions
on the pieces give the asserted isomorphism and its independence of $d$.
The homomorphism assertion follows fibrewise.  The formula for finite-group
first extensions and \cref{thm:finite-bundle-ext-one} give the
cross-prime vanishing. Additivity and exact inverse image give
the remaining statements.
\end{proof}

\subsection{Subobjects and infinitely many scalar operations}

Even though its fibres have finite length, an object of $\CAb(K)$ need
not be noetherian.  Take $K=\beta\mathbb N$, fix a prime $p$, and put
$M=\underline{\mathbb F_p}$.  For $V_n=\{1,\ldots,n\}\subseteq K$, let
$H_n$ equal $M$ on $V_n$ and the zero group on its complement.  Each $V_n$
is clopen, so $H_n\in\CAb(K)$, while
\[
H_1\subsetneq H_2\subsetneq\cdots\subseteq M.
\]
The ambient union has fibre $\mathbb F_p$ on $\mathbb N$ and zero on
$\beta\mathbb N\setminus\mathbb N$.  Its underlying set sheaf is not
locally constant, since $\mathbb N$ is not closed.  Thus finite fibres
neither give the ascending chain condition nor preserve coherence under
ambient increasing unions.

An infinite family of scalar operations gives a different phenomenon.
Let $R=\mathbb F_2[t_1,t_2,\ldots]$ and $K=\{0,1\}^{\mathbb N}$.
On the constant one-dimensional $\mathbb F_2$-vector sheaf, define
$t_i\cdot a=x_i a$ at $x\in K$. Every polynomial involves finitely
many coordinates, so it acts continuously. The underlying sort is
coherent, and \cref{thm:atomic} applies to this algebraic theory.
The fibre at $x$ is the module defined by evaluation
$t_i\mapsto x_i$. Distinct points yield nonisomorphic modules because the
only automorphism of the underlying one-dimensional $\mathbb F_2$-space
is the identity. Hence the entire module structure is not constant on any
nonempty open subset of $K$.

\printbibliography
\end{document}